\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{xcolor,microtype,fancyhdr,titlesec,booktabs,tabularx,array,needspace}
\usepackage[unicode,colorlinks,bookmarksopen]{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006961}
\definecolor{slate}{HTML}{506678}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Adam Henriksson},pdftitle={A positive answer to Shelah’s universality spectrum problem for countable theories}}
\newcommand{\running}{Shelah’s universality spectrum problem}
\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\normalfont\large\sffamily\bfseries\color{navy}}{\color{teal}\thesection}{.68em}{}
\titlespacing*{\section}{0pt}{11pt plus 3pt minus 1pt}{5pt}
\titleformat{\subsection}{\normalfont\normalsize\sffamily\bfseries\color{teal}}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\newcommand{\lead}[1]{\par\needspace{3\baselineskip}\textbf{\color{navy}#1.}\enspace}
\newcommand{\code}[1]{\texttt{\small #1}}

\newcommand{\Doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\proofmap}[1]{\par\begingroup\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.415\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule\textbf{Result}&\textbf{Lean declaration}\\\midrule
#1\bottomrule
\end{tabularx}\par\endgroup}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathcal T}
\newcommand{\U}{\mathcal U}
\newcommand{\G}{\mathcal G}
\newcommand{\cP}{\mathcal P}
\newcommand{\Th}{\operatorname{Th}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\ee}{\hookrightarrow_{\mathrm{el}}}
\newcommand{\we}{\hookrightarrow_{\mathrm{w}}}
\newcommand{\su}{\mathsf S}
\newcommand{\el}{\mathrm{el}}
\newcommand{\wk}{\mathrm{w}}
\newcommand{\ind}{\mathrm{i}}

\begin{document}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{first}
{\sffamily\small\color{slate}Preprint\quad $\cdot$\quad 11 December 2026\hfill Revised 26 December 2026\par}
\vspace{12pt}
{\sffamily\bfseries\fontsize{19}{23}\selectfont\color{navy}A positive answer to Shelah’s universality\\spectrum problem for countable theories\par}
\vspace{3pt}
{\sffamily\large\color{navy}Adam Henriksson\par}
\vspace{7pt}
{\small\textbf{Abstract.}
A model is universal if every model of its theory of the same
cardinality embeds elementarily into it. We construct a graph on
$\N$ whose complete theory has the least universality spectrum among
complete theories in countable languages with infinite models.
The graph can have arbitrarily large prescribed girth, and in every
model of its theory each edge has an endpoint of degree at most two.
For any infinite $\lambda\le\mu$, the least number of $\mu$-sized
hosts needed to accommodate all $\lambda$-sized models is as large as
possible, even for injective edge-preserving maps. A relational theory
with quantifier elimination, joint embedding and amalgamation attains
the same maximum for ordinary embeddings. For disjoint sums we give
an exact formula in terms of partial products indexed by completions.
The main results have been formalized in Lean~4.
This preprint has not undergone peer review.\par}

\section{Introduction}

Let $T$ be a complete first-order theory. At which infinite cardinals
$\lambda$ does it have a universal model? Under the generalized
continuum hypothesis every uncountable $\lambda$ larger than the size
of the theory has this property \cite[Section~1]{r4}. Without that
hypothesis the answer can depend on both $T$ and $\lambda$.
Kojman and Shelah \cite{r4} studied the universality spectrum of stable
unsuperstable theories. Shelah \cite[Problem~2.3(2)]{r10} asked which
theories have the smallest spectrum. We show that a single graph
theory attains the intersection of all the spectra in the countable
language case.

We work in ZFC. Unless otherwise specified, $T$ ranges over complete
theories in countable languages having an infinite model. For infinite
$\lambda\le\mu$, call a family of $\mu$-sized models of $T$ universal
at $(\lambda,\mu)$ if every $\lambda$-sized model of $T$ embeds
elementarily into some member. Call the members \emph{hosts} and write
$u_T(\lambda,\mu)$ for the least size of such a family. Thus
\[
 \Sp(T)=\{\lambda\ge\aleph_0:u_T(\lambda,\lambda)=1\}.
\]
See \cite[Definition~2.1]{r4}. For graphs the superscripts $\wk$,
$\ind$ and $\el$ indicate injective edge-preserving maps, induced
embeddings and elementary embeddings, respectively. All hosts remain
models of the specified theory, whatever the maps allowed.
We take the girth of a forest to be infinite.

\lead{Theorem 1}
For each integer $g\ge3$ there exists a simple graph $G$ on $\N$
whose complete theory $\G=\Th(G)$ in the language of adjacency
satisfies, simultaneously for all infinite $\lambda\le\mu$,
\begin{equation}\label{eq:max}
 u^{\wk}_{\G}(\lambda,\mu)=u^{\ind}_{\G}(\lambda,\mu)
 =u^{\el}_{\G}(\lambda,\mu)=\max_T u_T(\lambda,\mu).
\end{equation}
Every model of $\G$ has girth at least $g$ and no edge between two
vertices of degree at least three. In particular every nonempty
finite subgraph has a vertex of degree at most two. Moreover,
\begin{equation}\label{eq:least}
 \Sp(\G)=\bigcap_T\Sp(T).
\end{equation}
More precisely, if $(H_i)_{i\in I}$ is weakly universal for $\G$ at
$(\lambda,\mu)$, then for every such $T$ there is an elementarily
universal family $(J_i)_{i\in I}$ for $T$ with the same index set.

The quantities in \eqref{eq:max} are well defined. By
L\"owenheim--Skolem, each $T$ has a model of size $\lambda$. Take all
models on a fixed set of that size and extend each elementarily to
size $\mu$. This gives a covering family and shows $u_T(\lambda,\mu)>0$.
Renaming symbols allows the comparison to range over a set of languages.

Equality \eqref{eq:least} gives a least spectrum under inclusion,
also after restriction to uncountable cardinals. In the reverse
inclusion order of \cite[Definition~8.3(4)]{r10}, this makes the
theory a greatest element. Convention~8.1 of \cite{r10} uses ordinary
embeddings and assumes joint embedding, amalgamation and, for complete
theories, quantifier elimination. Section~3 gives a relational witness
meeting those requirements. The graph in Theorem~1 has the additional
property that even weak embeddings give the maximum.

\subsection*{Which cardinals occur in every spectrum?}
Kojman and Shelah \cite[Section~6]{r4} found theories with a greatest
spectrum in certain classes. A different question of Shelah
\cite[Question~1.1]{r9}, \cite[Question~0.1]{r11}, going back to
\cite[Section~4]{r8}, asks whether the common uncountable cardinals are
exactly
\[
 \{\lambda>\aleph_0:2^{<\lambda}=\lambda\}.
\]
At these cardinals special models exist and are universal
\cite[Section~10.4]{r2}. The converse would require a theory without
a universal model at each uncountable $\lambda$ with $2^{<\lambda}>\lambda$.
For $\lambda<2^{\aleph_0}$ one can use a theory with continuum many
complete one-types over the empty set. A universal model must realize
all of them. Kojman and Shelah \cite{r3} also give a large class of
cardinals with no universal linear order in ZFC and obtain corresponding
results for theories with the strict order property. We do not determine
the common cardinals. Equation \eqref{eq:least} reduces that question
to the one theory $\G$.

For countably many theories one can form a disjoint sum, as in
Shelah's construction of countable intersections \cite[Fact~1.1]{r11}.
With continuum many theories, a separate predicate for each summand
would exceed the language bound. Instead we use a countable supply of
structures meeting all finite requirements. A summand can then be
recognized by its complete theory. Sections~2 and~3 describe the
transfer of families. Section~4 builds the sparse graph and Section~5
computes the universality numbers of disjoint sums.

\section{An array of equivalence classes}

Fix a countable relational language $L$ with infinitely many symbols
of each positive arity and no nullary symbols. For each $L$-sentence
$\sigma$ having an infinite model choose a countably infinite model
$B_\sigma$ of it. Form a disjoint sum $D$ of countably many copies of
each $B_\sigma$. The equivalence relation $E$ records membership in the
same copy. The $L$-relations hold only inside copies. Write $D_a$ for
the structure on the class of $a$. By construction,
\begin{equation}\label{eq:ample}
 \text{every $L$-sentence with an infinite model holds in some $D_a$.}
\end{equation}
For an $L$-formula $\varphi$ on a specified list of $n$ variables,
including $n=0$, define a test
\begin{equation}\label{eq:test}
 P_\varphi(a,\bar b)\quad\Longleftrightarrow\quad
 \bigwedge_{i=1}^n E(a,b_i)\ \text{ and }\ D_a\models\varphi(\bar b).
\end{equation}
Relativizing quantifiers to $E(a,\cdot)$ defines the test in $D$.
The tuple may have repetitions. For a tautology in one variable the
test asserts membership in the class.

The next two lemmas use a more general setting. Let $S$ be an
ambient theory. In each $M\models S$ certain elements $a$, called
representatives, designate nonempty $L$-structures $M_a$ with specified
injections into $M$. Identify each $M_a$ with its image when evaluating
tests. Assume a single ambient formula for each $\varphi$ defines,
uniformly in $M$, that $a$ is a representative, the tuple lies in its
image and $\varphi$ holds in $M_a$. These images need not partition $M$.

\lead{Lemma 2}
Suppose some $D\models S$ satisfies \eqref{eq:ample}. Let $\lambda$
be infinite and at least the size of the ambient language. Every
$L$-structure $B$ of size $\lambda$ embeds elementarily into $M_a$ for
some $M\models S$ of size $\lambda$ and some representative $a$.

\begin{proof}
Introduce a name $c_b$ for every $b\in B$ and a name $a$. Require
$P_\varphi(a,\bar c_{\bar b})$ whenever $B\models\varphi(\bar b)$.
For a finite list, take the conjunction of the underlying $L$-formulas
and bind the finitely many distinct names existentially, using the
same variable for each occurrence of a given name. This sentence holds
in $B$. By \eqref{eq:ample} it holds in some $D_a$, whose witnesses
realize the list in $D$.

Compactness realizes all requirements. The one-variable tautology puts
all names in the designated image. Inequalities separate distinct
names, and testing either a formula or its negation gives elementarity.
Downward L\"owenheim--Skolem in the expanded language gives the required
size, since the $\lambda$ distinct names supply the lower bound.
\end{proof}

\lead{Lemma 3}
If $f:M\to N$ between models of $S$ preserves every test $P_\varphi$,
then for each representative $a$ it restricts to an elementary embedding
$M_a\ee N_{f(a)}$.

\begin{proof}
The tautology test and nonemptiness show that $f(a)$ is a representative
and the image lies in $N_{f(a)}$. At a tuple in $M_a$ apply the test
for whichever of $\varphi$ and $\neg\varphi$ holds. The truth values
agree. This includes inequalities, giving injectivity, and sentences,
corresponding to $n=0$.
\end{proof}

For the original disjoint sum, elementary embeddings between models
of $\Th(D)$ preserve the relativized tests. Section~5 describes the
class structures in all such models.

\section{Combining the possible images}

Let $T$ be a complete $L$-theory with an infinite model. Let $\lambda
\le\mu$ be infinite with the ambient language of size at most $\lambda$
and $|L|\le\mu$. Assume the hypotheses of Lemma~2.

\subsection*{A common target}
For $H\models S$ of size $\mu$, consider the structures $H_a$ that
model $T$. There are at most $\mu$ of them, each of size at most $\mu$.
They all embed elementarily into a single model $J_T(H)$ of $T$ of
size $\mu$. Indeed, take disjoint lists of names for their elementary
diagrams. The existential closure of a finite part of each diagram
holds in every model of $T$ by completeness. Such finite parts can
be realized together. There are at most $\mu\cdot\mu=\mu$ names.
Compactness and L\"owenheim--Skolem give the required size, including
when the list is empty or $\mu$ is singular.

For $B\models T$ of size $\lambda$ choose $C_T(B)\models S$ of size
$\lambda$ as in Lemma~2. If the allowed maps between ambient models
preserve all tests, then
\begin{equation}\label{eq:transfer}
 C_T(B)\longrightarrow H\qquad\Longrightarrow\qquad B\ee J_T(H).
\end{equation}
Indeed, Lemma~3 sends the chosen copy of $B$ elementarily into some
$H_a$, which therefore models $T$ and embeds into $J_T(H)$. The
choice of $C_T(B)$ is independent of $H$, and $J_T(H)$ is independent
of $B$. Each host can consequently be replaced once for the entire
family of inputs.

\subsection*{Changing the language}
Let $K$ be any countable language. Give each $K$-formula $\varphi$
on $n$ variables its own $(n+1)$-ary relation of $L$, true of
$(d,\bar b)$ precisely when $\varphi(\bar b)$ holds. The dummy first
argument accommodates sentences even without nullary symbols. Interpret
unused relations by fixed formulas of their arities. This presents
each $K$-structure $M$, including its functions and constants, as
an $L$-structure $M^L$ on the same set. Translation of formulas shows
that elementary equivalence is preserved.

Fix an infinite $M\models T$ for a complete $K$-theory $T$, and take
$H\models\Th(M^L)$. Give the elements of $H$ names and adjoin to
$T$ all the $K$-facts recorded by the predicates of $H$. A finite
list of such facts is satisfiable in $M$ because the existential
closure of the corresponding conjunction of atoms holds in $H$ and
thus in $M^L$. Compactness and L\"owenheim--Skolem give a model of
$T$ of size $|H|$ realizing all the facts. Composing an elementary
embedding of a presentation into $H$ with this interpretation of names
gives an elementary embedding of the original structure: there are
predicates for both $\varphi$ and $\neg\varphi$.

\subsection*{Ordinary embeddings}
Taking $S=\Th(D)$, \eqref{eq:transfer} and the change of language
already give a least spectrum. To obtain the stated relational witness,
take $G$ from Theorem~1, proved independently in Section~4, and put
$T^*=\Th(G^L)$. The preceding paragraph gives
$u_\G^{\el}(\lambda,\mu)\le u_{T^*}(\lambda,\mu)$, and
\eqref{eq:max} gives the reverse inequality.

The theory $T^*$ eliminates quantifiers. Translate a formula to the
original language and use its predicate, filling the dummy position
with any available free variable. A sentence is equivalent to a truth
constant by completeness. Every ordinary embedding between models of
$T^*$ is therefore elementary. For any theory a family universal for
elementary embeddings is also universal for ordinary ones, so $T^*$
attains the maximum for ordinary embeddings as well.

The common-target argument gives joint embedding. For amalgamation
identify the images of a common model $A$ in $B$ and $N$ and combine
their elementary diagrams with shared names on $A$. In a finite part
of the diagram of $N$, existentially bind the names outside $A$. The
resulting formula over $A$ holds in $N$, hence in $A$ and then in $B$.
Compactness gives the amalgam.

\subsection*{A variant for joint embedding}
For an incomplete $L$-theory with an infinite model and joint embedding,
keep all designated models of the theory and take their atomic and
negated atomic diagrams. A finite list of constraints can be met by
jointly embedding the finitely many models involved together with an
infinite model. Compactness and L\"owenheim--Skolem yield
\eqref{eq:transfer} with an ordinary embedding on the right.

\section{Encoding diagrams in a sparse graph}

Graphs can encode arbitrary structures \cite[Section~5.5]{r2}. Here
the code must survive every injective edge-preserving map even if the
host adds edges. We record true formulas at a single root using finite
configurations of edges and inequalities. We will realize all the
records at the relevant roots of a host in a single target model.

\subsection*{A countable table}
Fix a countable language $\U$ with infinitely many function and
relation symbols of every finite arity, including zero. Every countable
language embeds into $\U$ by renaming symbols. For each $\U$-sentence
$\sigma$ choose a structure $A_\sigma$ on $\N$ satisfying it if possible,
and an arbitrary structure on $\N$ otherwise. This catalogue meets
every finite list of requirements that can hold on $\N$, by taking
their conjunction.

Let $X$ consist of pairs $(\sigma,m)$ of a sentence and a natural
number. For every $\U$-formula $\varphi$ on $n$ variables put
\[
 R_\varphi\big((\sigma_0,m_0),\ldots,(\sigma_n,m_n)\big)
 \quad\Longleftrightarrow\quad A_{\sigma_0}\models\varphi(m_1,\ldots,m_n).
\]
The root selects the structure, and only the second coordinates of the
other entries are read. A sentence gives a unary relation at the root.

\subsection*{Tests preserved by weak embeddings}
Use tests built from edges and inequalities by finite conjunction,
substitution of variables and existential quantification. All of these
operations preserve truth under injective edge-preserving maps.
For example, the test for degree at least $m$ asks for $m$ distinct
neighbours. We construct a graph $F$, an injection $e:X\to F$, a
map $d:F\to X$ and for each $\varphi$ a test $Q_\varphi$ such that
\[
 \begin{aligned}
 R_\varphi(\bar a)&\ \Longrightarrow\ F\models Q_\varphi(e\bar a),\\
 F\models Q_\varphi(\bar v)&\ \Longrightarrow\ R_\varphi(d\bar v).
 \end{aligned}
\]
The maps act coordinatewise. We need the converse decoding implication
only in this fixed graph.

\subsection*{Records and positions}
Start with one data vertex for each element of $X$. For each pair
$(\varphi,\bar a)$ with $\bar a\in X^{n+1}$ add a record and distinct
position vertices $0,\ldots,n$ belonging to this record. Link position
$i$ to the data vertex $a_i$. Link the record to its positions exactly
when $R_\varphi(\bar a)$ holds. Give every link its own middle vertex,
so it is now a path of length two. The original vertices are called
hubs. Each hub has a role: data, record of $\varphi$ with its arity,
or position $i$.

Assign distinct natural numbers to the countably many roles. Attach
leaves to give every hub at least five neighbours and start a separate
ray at each hub. For a hub of role $j$, attach leaves along its ray so
that the vertex at distance $j+1$ has degree four and all other ray
vertices beyond the hub have degree three. To test for this role require
degree at least five at the hub and a walk of length $j+1$ from it
with no immediate reversal. Intermediate vertices must have degree at
least three and the last vertex degree at least four.

Only hubs have degree at least five. A qualifying walk must enter
the ray, since all other neighbours of the hub have degree at most two.
It must then go forward at every step. Thus the test reads the role
exactly. Two distinct hubs have a common neighbour precisely when the
hubs are linked.

To test a row, require the data role at all arguments, including the
root. Ask for a record of the specified role and, for each $i$, a
position of role $i$ linked to both that record and the given data
hub. Even a sentence requires position zero, so a false record cannot
pass. A true record has just one position of each required role.
This recovers the tuple even when some arguments coincide.

\subsection*{Subdivision and recovery}
For a simple graph $K$, subdivide every edge once, using a distinct
middle vertex for its unordered pair of endpoints, and attach
countably many leaves to each old vertex. In the new graph $K'$
the test
\[
 x\ne y,\qquad \deg(x),\deg(y)\ge3,\qquad
 \exists z\ (x\sim z\land z\sim y)
\]
recovers exactly the old adjacency relation. Only old vertices have
degree at least three, and a common neighbour of distinct old vertices
must be the middle vertex of their edge.

Apply this operation $g+1$ times to the graph of hubs and rays to
obtain $F$. Repeatedly substituting the displayed test for adjacency
recovers the relation used for the roles and links. Every vertex
required by the role and row tests participates in a recovered edge,
so the substitutions introduce no additional rows. Send each datum to
its hub by $e$. Define $d$ to invert $e$ on its image and to take any
fixed value elsewhere. The resulting tests satisfy both implications
for $R_\varphi$.

\subsection*{Girth and degrees}
Let $W$ be a nonempty finite set in $K'$ in which every vertex has
at least two distinct neighbours in $W$. No new leaf belongs to $W$.
A middle vertex in $W$ has both endpoints in $W$. Hence the old
vertices in $W$ form a nonempty, strictly smaller set in which each
vertex has two distinct neighbours in $K$. Indeed, distinct incident
middle vertices correspond to distinct other endpoints. Each subdivision
therefore raises any lower bound for the size of such a set by at
least one. The vertices of a cycle form such a set, so $F$ has girth
at least $g$.

Every edge in the last subdivision meets a vertex of degree at most
two. Failure would be witnessed by an edge and two lists of three
distinct neighbours, one list at each endpoint. A cycle of a specified
length below $g$ also has a finite witness. Both restrictions therefore
hold throughout $\Th(F)$. In any nonempty finite subgraph, either an
edge supplies a vertex of degree at most two or every vertex is isolated.

There are countably many formulas and tuples and at most countably
many auxiliary vertices at each step. The injection $e$ shows that
$F$ is infinite. Transport it along a bijection with $\N$ to obtain
$G$ and let $\G=\Th(G)=\Th(F)$.

\subsection*{Encoding an input}
Fix a countable language $K$, an injection of its symbols into $\U$
respecting kinds and arities, and a complete $K$-theory $T$ with an
infinite model. For a $K$-formula $\varphi$ write $Q_\varphi$ for the
test of its renamed formula. For $B\models T$ of size $\lambda$ we seek
a root $r$ and an assignment $b\mapsto f(b)$ in a model of $\G$
such that, for every tuple and formula, including sentences,
\[
 B\models\varphi(\bar b)\quad\Longrightarrow\quad
 Q_\varphi(r,f\bar b).
\]

A finite list is realizable in $F$. Conjoin its underlying formulas,
rename them into $\U$ and existentially bind the distinct elements,
using one variable for each. The resulting sentence $\sigma$ has a
model on $\N$: take a countably infinite elementary submodel of $B$
and interpret unused symbols arbitrarily. Hence $A_\sigma\models\sigma$.
For witnesses $m_b$ in $A_\sigma$, use $r=e(\sigma,0)$ and
$f(b)=e(\sigma,m_b)$. The first table implication provides all the
required tests.

Compactness and L\"owenheim--Skolem give a model $C_T(B)$ of $\G$
of size $\lambda$ realizing the entire diagram of tests. To ensure
the size, one may add $\lambda$ pairwise distinct auxiliary names
before applying compactness, since $F$ is infinite. The root and
assignment are kept fixed for this input.

\subsection*{Decoding a host}
Fix an infinite $M\models T$ and a host $H\models\G$ of size $\mu$.
Call a vertex $s$ \emph{live} if $H\models Q_\sigma(s)$ for every
$K$-sentence $\sigma$ true in $M$. For each live $s$ collect all
facts $\varphi(\bar h)$ for which $H\models Q_\varphi(s,\bar h)$.
This is an external collection of first-order tests and requires
no truth predicate in $H$.

Any finite list at one live root is jointly realizable in $M$.
Otherwise, writing $\delta(\bar x)$ for its conjunction using a single
variable for each distinct argument, we would have
$M\models\neg\exists\bar x\,\delta(\bar x)$. The negative sentence
would also pass its test at $s$. Take the conjunction of all these
graph tests and existentially bind the vertices, keeping one root
throughout. The resulting sentence holds in $H$, hence in $F$.
The second table implication decodes the witnesses in $F$. The first
coordinate of the decoded root selects a single $A_\tau$, and the
second coordinates of the arguments give an assignment in its
$K$-reduct. This assignment would satisfy $\delta$ in a structure
satisfying $\neg\exists\bar x\,\delta$, a contradiction.

Introduce names $c_{s,h}$ indexed by $H\times H$. At every live root
$s$, impose all the collected facts with $h$ named by $c_{s,h}$.
Different roots have disjoint lists of names, so every finite set of
requirements can be met in $M$. Compactness and L\"owenheim--Skolem
give a model $J_T(H)$ of $T$ of size $\mu$ interpreting the names by
$b_{s,h}$. Here $\mu^2=\mu$, and extra distinct names may again be
used to ensure size $\mu$, even if there are no live roots.

For a weak embedding $u:C_T(B)\we H$, every test survives. Since
$B\equiv M$, the root $u(r)$ is live. The map
\[
 b\longmapsto b_{u(r),\,u(f(b))}
\]
preserves all true formulas. Applying this also to inequalities and
negated formulas proves that the map is an elementary embedding.
This is \eqref{eq:transfer} for weak graph embeddings.

\subsection*{Proof of Theorem 1}
Replace each host $H$ in a weakly universal family by $J_T(H)$.
The index set is unchanged, and
\[
 u_T(\lambda,\mu)\le u_\G^{\wk}(\lambda,\mu)
 \le u_\G^{\ind}(\lambda,\mu)\le u_\G^{\el}(\lambda,\mu).
\]
Taking $T=\G$ forces equality among the three graph numbers. This
proves \eqref{eq:max}. Setting $\mu=\lambda$ gives \eqref{eq:least},
since each number is positive. The same graph works for all pairs
of sizes.\hfill$\square$

\subsection*{Forcing extensions}
Individual spectra may change in a forcing extension, but the same
graph still witnesses the comparison. Fix the catalogue, graph and
tests in the ground model. The extension has the same finite formulas
and preserves truth in each fixed structure. If a sentence has no
infinite model, completeness gives a finite proof of contradiction
from the sentence and finitely many lower bounds on size. That proof
persists. Thus the old catalogue still meets every sentence having a
model on $\N$ in the extension. The two table implications concern
fixed finite tests and tuples, so they persist as well. Renaming and
the host construction can now be performed in the extension for its
theories and cardinals. This observation is separate from the formal
proofs.

\section{An exact product formula}

Let $L$ be a relational language of infinite cardinality $\kappa$,
with each symbol of positive finite arity. Let $A$ be a satisfiable
$L$-theory containing the axioms of infinity. Write $\T$ for its
complete consistent extensions, closed under logical consequence.

Equivalently, start with a nonempty closed family of complete theories
of infinite structures in the logic topology. A basic open set consists
of the theories containing a given sentence. Take $A$ to be the common
sentences of the family. Every outside point contains a sentence whose
basic open set misses the family. Its negation belongs to $A$, excluding
that point. Conversely the set of completions of $A$ is closed.

For every sentence $\sigma$ consistent with $A$, choose a model of
$A\cup\{\sigma\}$ of size $\kappa$. Take $\kappa$ copies of each chosen
model in a disjoint sum, with an equivalence relation $E$ for lying
in the same summand. Let $\su_A$ be its complete theory. We will see
that this theory is independent of the choices.

For $\nu\ge\kappa$ fix a set of size $\nu$. A \emph{profile} at
$\nu$ is a partial function $p$ on $\T$ with $|\dom p|\le\nu$, where
$p(T)$ is a model of $T$ on this fixed set. The domain can be empty.
Write $\cP_\nu$ for the set of profiles. For $\kappa\le\lambda\le\mu$,
$p\in\cP_\lambda$ and $q\in\cP_\mu$, define
\begin{equation}\label{eq:profile}
 p\preceq q\quad\Longleftrightarrow\quad
 \dom p\subseteq\dom q\ \text{ and }\
 p(T)\ee q(T)\quad(T\in\dom p).
\end{equation}
The embeddings in different coordinates are independent.

\lead{Theorem 4}
The universality number of the disjoint sum is
\begin{equation}\label{eq:prod}
 u_{\su_A}(\lambda,\mu)=
 \min\bigl\{|\mathcal Q|:\mathcal Q\subseteq\cP_\mu,\
      \forall p\in\cP_\lambda\ \exists q\in\mathcal Q\ (p\preceq q)\bigr\}.
\end{equation}
For $\lambda=\mu$ the right side is the cofinality of the preorder.
In particular, for $\lambda\ge\kappa$,
\begin{equation}\label{eq:one}
 \lambda\in\Sp(\su_A)
 \quad\Longleftrightarrow\quad
 |\T|\le\lambda\ \text{ and }\ \lambda\in\bigcap_{T\in\T}\Sp(T).
\end{equation}
The size condition expresses the need for a single host to accommodate
every completion.

\subsection*{Elementary comparison of sums}
Call a disjoint sum \emph{dense over $A$} if every class models $A$
and every sentence consistent with $A$ holds in infinitely many
classes. These requirements are first-order schemes. Relativize each
axiom of $A$ to the class of an arbitrary representative. For each
consistent sentence and each positive integer $m$, require $m$
pairwise inequivalent representatives whose classes satisfy that
sentence. Together with the equivalence axioms and the requirement
that relations hold only within a class, these schemes hold in every
model of $\su_A$.

Conversely, all dense sums are elementarily equivalent. We prove this
and characterize their elementary embeddings by a local comparison
in the spirit of Feferman and Vaught \cite{r1}. For a formula $\psi$
of the sum language with variables in a finite set $I$, we claim
that there is a finite list $P$ of $L$-formulas on $I$ with the
following property.

Consider assignments to $I$ in two dense sums that induce the same
partition of $I$ into equivalence classes. For each block, retain
its assigned entries in the corresponding pair of classes and fill
the other coordinates with elements of those classes. If for every
block there is a choice of fillings for which the local tuples agree
on $P$, the original assignments agree on $\psi$. Choices of fillings
may differ from block to block.

For equality, use local equality when both entries are in the same
block. The partition decides $E$. For an $L$-atom use the local atom
when all its entries are in one block. Otherwise it is false. Positive
arity ensures there is a block to consider. For a Boolean combination
take the union of the finite lists.

For $\exists z\,\chi$, let $P'$ be the list for $\chi$ on
$I\cup\{z\}$. For each Boolean pattern on $P'$ let $\delta$ be the
conjunction specifying its signs. Use all the local formulas
$\exists z\,\delta$ as the new list. If a witness lies in an occupied
class, use that block's matching fillings and match the witness's
pattern in the corresponding class. For each other occupied class
choose a local value of $z$ arbitrarily and match its pattern in
the same way.

If the witness lies in a new class, fill the old coordinates there
arbitrarily. The existential closure of its pattern is consistent
with $A$. Density supplies an unused class on the other side realizing
that sentence. In either case all extended blocks now meet the
induction hypothesis. Interchanging the two sums gives the converse
and proves the claim.

The empty assignment gives elementary equivalence. A map that takes
distinct classes to distinct classes by local elementary embeddings
is elementary: transport each filling by the appropriate embedding.
Conversely an elementary embedding preserves and reflects $E$ and
restricts to an elementary embedding on each class by relativization.

\subsection*{From sums to profiles}
For $\nu\ge\kappa$ and $p\in\cP_\nu$, let $D_\nu(p)$ contain $\nu$
copies of every chosen background model and $\nu$ copies of $p(T)$
for every $T\in\dom p$. This sum is dense over $A$ and has size $\nu$.
There are at most $\kappa$ background sentences and at most $\nu$
extra coordinates. The background is nonempty even for the empty
profile.

For $H\models\su_A$ of size $\nu$, define $p_H\in\cP_\nu$ on the
theories of the classes occurring in $H$. There are at most $\nu$
of these theories. For each of them combine the corresponding classes
into one elementary target of size $\nu$ as in Section~3 and transport
it to the fixed set of size $\nu$. Each class embeds elementarily
into its coordinate.

If $p\in\cP_\lambda$, $|H|=\mu$ and $D_\lambda(p)\ee H$, each
$p(T)$ embeds elementarily in a class of $H$ with theory $T$.
Composition with the embedding into its coordinate gives $p\preceq
p_H$. Hence a covering family of hosts yields a covering family of
profiles with the same index set.

\subsection*{From profiles to sums}
Given $B\models\su_A$ of size $\lambda$, form $p_B$ as above. If
$p_B\preceq q$ for $q\in\cP_\mu$, each class of $B$ embeds elementarily
into the corresponding $q(T)$. Send distinct classes to distinct
copies in $D_\mu(q)$. Since $\lambda\le\mu$ there are enough copies,
also for singular $\mu$. By the comparison of sums the assembled
map is elementary. This yields the reverse reduction, again with the
same index set. Removing repetitions by taking ranges proves
\eqref{eq:prod}, including attainment of the minimum.

At $\lambda=\mu$ a profile covering every profile must cover each
singleton-domain profile. Its domain is therefore all of $\T$, and
its value at each $T$ is universal. Conversely, if $|\T|\le\lambda$
and each coordinate has a universal model, these models form one
profile covering all others. This proves \eqref{eq:one}.\hfill$\square$

\subsection*{Languages of bounded size}
Use $\kappa$ relation symbols of every positive arity and let $A$
require only infinitude. A language of size at most $\kappa$ has at
most $\kappa$ formulas on finite variable lists. The presentation by
predicates and the transfer of families in Section~3 thus apply.
The resulting $\su_A$ attains the maximum over complete theories
with an infinite model and language size at most $\kappa$ for all
$\kappa\le\lambda\le\mu$.

There are exactly $2^\kappa$ completions. The upper bound counts sets
of sentences. For the lower bound let each of $\kappa$ unary predicates
independently be full or empty. The union of the domains in any
covering family $\mathcal Q$ must contain all completions. Counting,
as in the type argument in \cite[Introduction]{r3}, gives
\[
 2^\kappa\le|\mathcal Q|\cdot\mu,\qquad
 \mu<2^\kappa\ \Longrightarrow\ u_{\su_A}(\lambda,\mu)\ge2^\kappa .
\]
For $\kappa=\aleph_0$, formula \eqref{eq:prod} therefore computes
the maximum in \eqref{eq:max}. In particular, if
$\aleph_0\le\mu<2^{\aleph_0}$, then
\[
 u_\G^\wk(\aleph_0,\mu)=u_\G^\el(\aleph_0,\mu)=2^{\aleph_0}.
\]
The upper bound follows by counting graphs on $\N$ and extending
each countable model elementarily to size $\mu$.

\subsection*{Removing the language bound}
When the language may grow with the cardinal, there is no absolute
least spectrum. Indeed, set $\kappa=\lambda=\mu$ above. By Cantor's
theorem there is a complete theory in a language of size at most
$\lambda$ without a universal model at $\lambda$.

On the other hand, every fixed complete theory $T$ with an infinite
model has arbitrarily large cardinals in its spectrum. This follows
from the theory of special models \cite[Section~10.4]{r2}, \cite{r6}.
For a direct argument start with an infinite $M_0\models T$ at least
as large as the language and any given bound. Given $M=M_n$, use
constants for $M$ and a block of variables indexed by $M$. For every
set of formulas with these parameters and variables that is finitely
satisfiable in $M$, take a separate copy of the block. Require all
the resulting formulas together with the elementary diagram of $M$.
Finite lists are realizable independently on the different blocks.
Compactness gives an elementary map $M_n\ee M_{n+1}$.

Suppose two tuples in $B\models T$ and $M_n$, indexed by the same
set, agree on all formulas. Adjoin to the tuple in $B$ any further
block indexed by $M_n$. Its type over the old tuple, with the old
entries replaced by their counterparts in $M_n$, is finitely
satisfiable there: existentially bind the new variables of any finite
part and use agreement on the old tuple. Hence the block is realized
in $M_{n+1}$ and the extended tuples again agree on all formulas.

Set $\theta=|\coprod_{n<\omega}M_n|=\sup_n|M_n|$. Name the elements
of each stage separately. Require every formula in these names that
holds at all sufficiently late stages under the given maps. Each
finite list holds in some stage. Compactness and L\"owenheim--Skolem
give a model $J\models T$ of size at most $\theta$. The names induce
elementary maps $M_n\ee J$ that agree along the chain, since the
corresponding equalities hold eventually. Thus $|J|\ge\sup_n|M_n|$
and $|J|=\theta$.

Index any $B\models T$ of size $\theta$ by the disjoint union of
the stages. Start with empty tuples in $B$ and $M_0$, using completeness.
Match the block indexed by $M_n$ in $M_{n+1}$ while retaining all
earlier matches. The resulting map $B\to J$ is elementary since every
finite tuple occurs by some stage. Thus $\theta\in\Sp(T)$. At this
very cardinal a competing theory in a language of size at most
$\theta$ lacks a universal model, proving the assertion.

\section{Concluding remarks}

Theorem~1 replaces the problem of determining the intersection of all
countable-language spectra by the study of a single sparse graph.
The counting argument for $\aleph_0\le\mu<2^{\aleph_0}$ does not
determine what happens at larger host sizes. The construction also
uses a choice of structure $A_\sigma$ for each sentence. Finding a
familiar graph with the same extremal property remains an interesting
question.

\section*{Formal verification}
The files use Lean~4.36.0 \cite{r7} and Mathlib \cite{r5}.
All names below belong to \code{LeastSpectrum}. The catalogue can be
any list with the stated realization property. The Lean subdivision
reserves a vertex for each finite subset of old vertices. Unused
vertices remain isolated and cannot affect a recovered edge. The
formal theorem permits every natural $g$, in particular $g\ge3$.
The forcing observation in Section~4 is outside the formalization.

\proofmap{
Theorem 1 & \code{graph\_universality}\\
Transfer of families & \code{reduction\_maps}, \code{same\_index}\\
Lemmas 2 and 3 & \code{Arrays.lemma2}, \code{Arrays.lemma3}\\
Joint embedding variant & \code{Arrays.joint\_embedding\_variant}\\
Ordinary embeddings & \code{ordinary\_comparison}\\
Arbitrary catalogue & \code{catalogue\_comparison}\\
Theorem 4 & \code{Sums.theorem4}, \code{Sums.product\_minimum}\\
Closed families & \code{Sums.spectrum\_closed}\\
Bounded languages & \code{Bounded.bounded\_maximum}, \code{Bounded.lower\_power}\\
No absolute least spectrum & \code{Limit.arbitrarily\_large}, \code{Limit.no\_absolute\_least}\\
}

\par\needspace{5\baselineskip}
\begingroup\small
\textbf{Use of AI tools.} AI tools assisted with research, programming and writing. The main AI contributions
to the proof came from ChatGPT (GPT-6.3 Astra). The author is responsible for the content.
\par\endgroup

\end{document}